\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={ABC implies Serre's uniformity conjecture},
            pdfauthor={Lucas Hamada}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem*{remarks}{Remarks}
\newtheorem*{remark}{Remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\ndeg}{\widehat{\deg}_{\mathrm{av}}}
\newcommand{\hp}{h_{\mathrm F}^+}
\newcommand{\hf}{h_{\mathrm F}}
\newcommand{\ABC}{\((\mathrm{ABC}_\epsilon)\)}

\title[ABC implies Serre's uniformity conjecture]{ABC implies Serre's uniformity conjecture}
\author{Lucas Hamada}
\address{Institute of Science Tokyo, Tokyo, Japan}
\email{lucas.h.r.hamada@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
Let \(E\) be an elliptic curve over \(\Q\) without complex multiplication.
Write \(A/B\) for its \(j\)-invariant in lowest terms, and let \(p\) be a
prime for which the Galois representation on \(E[p]\) is not surjective. We
show that the radical of \(1728AB(A-1728B)\) is at most
\(\max(|A|,B)^{c+o(1)}\) as \(p\to\infty\), uniformly in \(E\), where
\(c=5/6+\sqrt2/9<1\). For \(p\ge10^{10}\) the exponent \(499/500\)
suffices. Hence any abc inequality with exponent \(1+\epsilon\), where
\(\epsilon<c^{-1}-1\), implies that the representation on \(E[p]\) is surjective for every such
\(E\) and every \(p\) larger than an explicit bound.

The proof rests on three facts. First, at the primes where the radical is
large, inertia acts on \(E[p]\) through elements of order three or four of
the normalizer of a nonsplit Cartan subgroup. Second, at such a prime \(E\)
is congruent to a curve with complex multiplication, so the graph in
\(E\times E\) of the inertia element lies, modulo a power of the prime, on
the graph of an automorphism of that curve. Third, since \(E\) has no complex
multiplication, such graphs impose independent conditions on the sections
of line bundles on \(E\times E\). The product formula, applied to one
evaluation determinant, then gives the bound.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

Let \(E\) be an elliptic curve over \(\Q\) without complex multiplication.
For a prime \(p\), the action of \(\Gal(\overline\Q/\Q)\) on the
\(p\)-torsion of \(E\) gives a homomorphism
\[
 \bar\rho_{E,p}\colon\Gal(\overline\Q/\Q)\to\GL_2(\F_p).
\]
Serre proved that \(\bar\rho_{E,p}\) is surjective for all \(p\) large
enough in terms of \(E\) \cite[\S4.2, th.~2]{Serre}. He asked whether ``large enough''
can be chosen independently of \(E\) \cite[\S4.3]{Serre}. We say that \(p\)
is \emph{nonsurjective} for \(E\) if \(\bar\rho_{E,p}\) is not surjective.
The known results may be summarized as follows.

(a) If \(p>37\) is nonsurjective, the image of \(\bar\rho_{E,p}\) is the
normalizer of a nonsplit Cartan subgroup \cite[th.~1.5]{FL}. This rests on
the work of Mazur on the Borel case \cite{Mazur}, of Bilu, Parent and
Rebolledo on the split Cartan case \cite{BiluParent,BPR}, and of Serre on the
exceptional case; see the introduction of \cite{FL}.

(b) The remaining case is a question on the rational points of the modular
curves \(X_{\rm ns}^+(p)\), and it is open. For a fixed \(p\), these points
are finite in number by Faltings \cite{Faltings}, but no bound uniform in
\(p\) is known.

(c) Under the abc conjecture, Elkies showed that the heights of these
points are effectively bounded \cite{Elkies}. His argument goes through a
Belyi map of each curve, so the bound depends on \(p\). Furio and Lombardo obtained an abc
implication for the curves that carry, in addition, a level structure of
type \(X_{\rm ns}^+(7)\) \cite[prop.~1.8]{FL7}.

The present paper treats every nonsurjective prime \(p\) at once, with no
auxiliary level, and its main estimate (Theorem~\ref{thm:main}) is
unconditional. The tools themselves are not new.
\begin{itemize}
\item The quotient of \(E\times E\) by the graph of an element of the Cartan
subgroup already appears in Le Fourn's isogeny estimate
\cite[proof of th.~4.2]{LeFourn}. We divide instead by the graph of an
inertia element, and use the quotient to bound multiplicities of divisors.
\item The comparison of local divisibilities with heights through one
determinant follows Bost's slope method \cite{Bost} and the proofs of
isogeny estimates \cite{GRiso}.
\item The determinant identity used to compute the degree of the source
(Proposition~\ref{prop:theta-metrics}) is a line-bundle form of the elliptic
determinant evaluation of type \(A\) \cite{RosSch}.
\end{itemize}
What is new is the way these tools are combined. Local congruences forced
by inertia are compared with the global rigidity of a non-CM abelian
surface, uniformly in \(p\).

Write \(j(E)=A/B\) in lowest terms, with \(B>0\), and put
\[
 h=\log\max(|A|,B),\qquad T=A-1728B,\qquad R=\rad(1728ABT),
\]
where \(\rad(n)\) is the product of the primes dividing \(n\). The integers
\(A\) and \(T\) are nonzero, since \(E\) has no complex multiplication. Put
\(c=5/6+\sqrt2/9=0.9904\ldots\) The main result is unconditional.

\begin{theorem}\label{thm:main}
For every \(\eta>0\) there is an effectively computable number \(p_\eta\)
with the following property. For every elliptic curve \(E\) over \(\Q\)
without complex multiplication, and every prime \(p>p_\eta\) that is
nonsurjective for \(E\), one has
\[
 \log R\le(c+\eta)h .
\]
Moreover, \(\log R\le\frac{499}{500}h\) whenever \(p\ge10^{10}\) is
nonsurjective for \(E\).
\end{theorem}

\begin{remarks}
1) The number \(p_\eta\) does not depend on \(E\).

2) The abc conjecture predicts \(\log R\ge(1-o(1))h\). Theorem~\ref{thm:main}
therefore says that a curve with a large nonsurjective prime has an
abnormally small radical.

3) The constant \(c\) is the limit of an explicit family of bounds
(n\textsuperscript{o}~\ref{sec:theorem4}). The value \(499/500\) comes from
one member of that family.
\end{remarks}

For \(\epsilon>0\) we denote by \ABC\ the following assertion: there is a
constant \(K_\epsilon>0\) such that
\begin{equation}\label{eq:abc}
 \max(|x|,|y|,|z|)\le K_\epsilon\,\rad(xyz)^{1+\epsilon}
\end{equation}
for all pairwise coprime nonzero integers \(x,y,z\) with \(x+y=z\).

\begin{theorem}\label{thm:abc}
Assume \ABC\ for some \(\epsilon\) with \(0<\epsilon<c^{-1}-1\). Then there
is a number \(p_0\), computable from \(\epsilon\) and \(K_\epsilon\), such
that \(\bar\rho_{E,p}\) is surjective for every elliptic curve \(E\) over
\(\Q\) without complex multiplication and every prime \(p>p_0\). For
\(\epsilon=10^{-3}\) one may take
\[
 p_0=\max\bigl\{10^{10},\ \lceil600000\log(1728K_{1/1000})\rceil\bigr\}.
\]
\end{theorem}

Thus a single abc inequality implies Serre's uniformity conjecture over
\(\Q\). Two consequences are given in n\textsuperscript{o}~\ref{sec:consequences},
namely an explicit bound under Baker's form of the abc conjecture
(Corollary~\ref{cor:baker}), and the triviality of mod \(p\) congruences
between an elliptic curve and a curve with complex multiplication, for
\(p\) larger than a bound that depends on neither curve
(Corollary~\ref{cor:CM}). For a fixed curve with complex multiplication,
the latter was known to follow from abc; the new point is the uniformity.

\subsection*{Principle of the proof}

Let \(p\) be a large nonsurjective prime, so that the image of
\(\bar\rho_{E,p}\) is the normalizer \(N_p\) of a nonsplit Cartan subgroup.
An elementary count (Proposition~\ref{prop:radcount}) gives
\[
 \log R\le\Bigl(\frac56+\frac1p\Bigr)h+\frac23\log S_3
 +\frac12\log S_{4,{\rm lin}}+\frac12W+O(\log p).
\]
Here \(S_3\), \(S_{4,{\rm lin}}\) and \(W\) are built from the primes
\(q\nmid6p\) at which \(j\) is not a cube or \(j-1728\) is not a square. At
such a prime, inertia acts on \(E[p]\) through an element \(\gamma\) of
\(N_p\cap\SL_2\) of order \(3\), \(4\) or \(6\). For \(S_3\) and
\(S_{4,{\rm lin}}\) it lies in the Cartan subgroup, and for \(W\) it does
not. It is therefore enough to prove that \(\log S_3\) and
\(\log S_{4,{\rm lin}}\) are \(O(h/p)\), and that
\(W\le(2\sqrt2/9+\eta)h\) (Theorem~\ref{thm:inertia}). Note that
\(2\sqrt2/9<1/3\).

These bounds rest on three facts.

\emph{Proximity to complex multiplication.} At a prime \(q\) as above,
\(E\) is congruent modulo a power of \(q\) to a curve with complex
multiplication, and \(\gamma\) is induced by an automorphism \(\alpha\) of
that curve. Hence the graph
\(\Gamma_\gamma=\{(P,\gamma P):P\in E[p]\}\) lies, modulo that power of
\(q\), on the graph of \(\alpha\) in \(E\times E\)
(Proposition~\ref{prop:depth}).

\emph{Coherence.} Since the image is all of \(N_p\), only a few \(\gamma\)
occur: one pair of order three, one pair of order four in the Cartan
subgroup, and one class of \(p+1\) antilinear elements
(Lemma~\ref{lem:group}).

\emph{Rigidity.} Since \(E\) has no complex multiplication,
\(\NS(E\times E)\) has rank three. A divisor on \(E\times E\) through the
\(p^2\) points of \(\Gamma_\gamma\), with multiplicity \(k\), therefore has
degree at least about \(kp/\sqrt2\) (Proposition~\ref{prop:injectivity}).

We evaluate the sections of a line bundle of bidegree \((d,d)\) on
\(E\times E\), with their derivatives of order less than \(k\), at the
points of \(\Gamma_\gamma\). For \(d\) slightly less than \(kp/\sqrt2\), the
evaluation map is injective by the third fact. By the first, it is
divisible by a large power of \(q\) at every prime where \(\Gamma_\gamma\) is
close to the graph of an automorphism. We apply the product formula to one
nonzero determinant (Lemma~\ref{lem:filtered-det}), and compute the degree of
the source with theta functions (Proposition~\ref{prop:theta-metrics}). This
bounds the weighted sum of the exponents of proximity by the height of
\(E\) (Proposition~\ref{prop:global}). 
Each hypothesis is thus used once:
the abc inequality in the final comparison of \(\log R\) with \(h\), the
structure of the image through inertia, and the absence of complex
multiplication through the rank of \(\NS(E\times E)\).

\subsection*{Contents of the paper}

The paper is organized as follows. \S1 contains the group
theory of \(N_p\), the structure of the image, and two height estimates. \S2
contains the radical count, the proximity to complex multiplication, and the
weights with which the graphs occur. \S3 proves the zero estimate on
\(E\times E\), and \S4 the divisibility at the primes of proximity. \S5
states the degree of the source of the evaluation map; the proof, by theta
functions, is in Appendix~\ref{sec:theta}. \S6 applies the product formula,
and \S7 proves Theorems~\ref{thm:main} and~\ref{thm:abc}. \S8 proves the two consequences.
Appendix~\ref{app:constants} checks the numerical constants.

None of the constants is optimal. The constant \(c\), however, is the limiting
exponent obtained from the bounds of
n\textsuperscript{o}~\ref{sec:theorem4}. For a single graph, the range of injectivity
\(d<kp/\sqrt2\) is also the range allowed by counting dimensions
(Remark~1 after Proposition~\ref{prop:injectivity}). To lower \(c\), one would need a
larger local exponent, or cheaper derivatives.

\subsection*{Conventions}

Logarithms are natural, and \(v_q\) is the \(q\)-adic valuation, with
\(v_q(q)=1\). A sum over an empty set is \(0\), and a product over an empty
set is \(1\). We write ``n\textsuperscript{o}~\(x.y\)'' for paragraph \(x.y\).

\subsection*{Notation}

Throughout the paper we use the following notation.
\begin{itemize}
\item \(E\) is an elliptic curve over \(\Q\) without complex
multiplication, with \(j=j(E)=A/B\), \(\gcd(A,B)=1\) and \(B>0\).
\item \(h=\log\max(|A|,B)\), \(T=A-1728B\), and \(R=\rad(1728ABT)\).
\item \(p_\ast=14\,000\,000\), and \(p>p_\ast\) is a prime that is
nonsurjective for \(E\); the letter \(q\) denotes another prime.
\item \(E[p]\) is identified with \(\F_{p^2}\) as an \(\F_p\)-vector space,
so that the image of \(\bar\rho_{E,p}\) is \(N_p\)
(n\textsuperscript{o}~\ref{sec:image}).
\item \(C_p=\F_{p^2}^\times\) is the nonsplit Cartan subgroup, acting by
multiplication, and \(\iota(x)=x^p\).
\item \(N_p=C_p\rtimes\langle\iota\rangle\) is its normalizer. The elements
of \(C_p\) are called \emph{linear}, and the elements \(\xi\iota\) of
\(N_p\smallsetminus C_p\) \emph{antilinear}.
\item \(H=N_p\cap\SL(E[p])\), and \(T_p=C_p\cap\SL(E[p])\) is the norm-one
torus, which is cyclic of order \(p+1\).
\end{itemize}

\section{Preliminaries}\label{sec:prelim}

\subsection{The normalizer of a nonsplit Cartan subgroup}\label{sec:normalizer}

\begin{lemma}\label{lem:group}
\begin{enumerate}
\item[(i)] One has \((\xi\iota)^2=\Nm(\xi)\) and
\(\det(\xi\iota)=-\Nm(\xi)\). Every antilinear element of \(H\) satisfies
\(g^2=-1\), hence has order four.
\item[(ii)] The antilinear elements of \(H\) are the \(p+1\) elements
\(\xi\iota\) with \(\Nm(\xi)=-1\), and they are conjugate under \(C_p\).
\item[(iii)] The elements of \(H\) of order three or six lie in \(T_p\), and
they exist only if \(p\equiv2\pmod3\). The elements of order four of \(T_p\)
exist only if \(p\equiv3\pmod4\).
\end{enumerate}
\end{lemma}

\begin{proof}
One has \((\xi\iota)^2(x)=\xi(\xi x^p)^p=\Nm(\xi)x\). Multiplication by
\(\xi\) has determinant \(\Nm(\xi)\), and \(\iota\) acts by \(1\) on
\(\F_p\) and by \(-1\) on the elements of trace zero. This proves (i).

By (i), the antilinear elements of \(H\) are the \(\xi\iota\) with
\(\Nm(\xi)=-1\). These \(\xi\) form a coset of the norm-one group. Conjugation
by \(\lambda\in C_p\) changes \(\xi\) into \(\xi\lambda^{1-p}\), and
\(\lambda^{1-p}\) runs over the norm-one group (Hilbert's Theorem~90 for
\(\F_{p^2}/\F_p\)). This proves (ii).

An element of order three or six is not antilinear, by (i), so it lies in
the cyclic group \(T_p\) of order \(p+1\). Hence (iii).
\end{proof}

\subsection{The image and the denominator of \(j\)}\label{sec:image}

\begin{theorem}[Le Fourn--Lemos]\label{thm:image}
If \(p>p_\ast\) is nonsurjective for \(E\), the image of \(\bar\rho_{E,p}\)
is the normalizer of a nonsplit Cartan subgroup.
\end{theorem}

This is \cite[th.~1.2(a)]{LFL}. Furio and Lombardo prove the same for
\(p>37\) \cite[th.~1.5]{FL}, but we need it only for \(p>p_\ast\).

\begin{lemma}\label{lem:den}
The integer \(B\) is a \(p\)-th power, and \(v_p(j)\ge0\).
\end{lemma}

\begin{proof}
Let \(q\) be a prime with \(v_q(j)<0\). Over \(\Q_q\), the curve \(E\) is a
quadratic twist of a Tate curve with parameter \(Q\), where
\(v_q(Q)=-v_q(j)\).

\emph{The case \(q\ne p\).} Over the maximal unramified extension of
\(\Q_q\), every unit is a \(p\)-th power, and inertia acts trivially on
\(\mu_p\). If \(p\nmid v_q(Q)\), the \(p\)-th roots of \(Q\) generate a
ramified extension. The exact sequence
\(0\to\mu_p\to E[p]\to\Z/p\Z\to0\) then shows that the image of inertia
contains an element of order \(p\). The quadratic twist only changes this
element by a sign. But \(|N_p|=2(p^2-1)\) is prime to \(p\). Hence
\(p\mid v_q(j)\). Since \(v_q(B)=-v_q(j)\) for every \(q\mid B\), the integer
\(B\) is a \(p\)-th power.

\emph{The case \(q=p\).} Inertia acts on \(\mu_p\) through the cyclotomic
character, whose image is \(\F_p^\times\). The same exact sequence gives an
element of the image of inertia whose eigenvalues lie in \(\F_p^\times\) and
have a ratio of order \(p-1\). No element of \(N_p\) has this property:
\begin{itemize}
\item a linear element with an eigenvalue in \(\F_p\) is a scalar, since the
eigenvalues of multiplication by \(\xi\) are \(\xi\) and \(\xi^p\);
\item an antilinear element has scalar square and is not a scalar, so its
eigenvalues have ratio \(-1\).
\end{itemize}
Hence \(v_p(j)\ge0\).
\end{proof}

\subsection{Two height estimates}\label{sec:heights}

We use the stable Faltings height \(\hf(E)\), normalized as follows.
At the finite places of a field over which \(E\) is semistable we use the
lattice of minimal invariant differentials. At an archimedean place we write
\(E(\C)=\C/(\Z+\tau\Z)\) with \(\tau\) in the standard fundamental domain,
put \(y=\operatorname{Im}\tau\), and use \(\|dz\|^2=y/\pi\).
Put \(\hp=\max(0,\hf(E))\), \(Q=e^{2\pi i\tau}\) and
\(\Delta(Q)=Q\prod_{m\ge1}(1-Q^m)^{24}\).

\begin{lemma}\label{lem:heights}
One has \(12\hf(E)=\log B-\log(|\Delta(Q)|y^6)-6\log(4\pi)\). Consequently
\begin{equation}\label{eq:height-upper}
 12\hp\le h+20,\qquad 2\pi y\le\log\max(1,|j|)+13\le h+20 .
\end{equation}
\end{lemma}

\begin{proof}
For a nonzero invariant differential \(\alpha\), the number
\(|\Delta(E,\alpha)|_v\|\alpha\|_v^{12}\) does not change when \(\alpha\) is
rescaled at the place \(v\).

At a finite place we compute it with a minimal differential. It is then
the absolute value of the minimal discriminant, whose normalized valuation
is \(0\) at a good place and \(-v_q(j)\) at a multiplicative place. The
corresponding sum over the finite places is therefore \(\log B\). At
infinity we compute it with \(2\pi i\,dz\), whose squared norm is \(4\pi y\)
and whose discriminant is \(\Delta(Q)\). The product formula for
\(\Delta(E,\alpha)\) gives the identity.

For the estimates, note that \(|Q|\le e^{-\pi\sqrt3}<1/200\). The product
for \(\Delta\) then gives \(-\log|\Delta(Q)|\le2\pi y+1\) and
\(|\Delta(Q)|<2|Q|\).
If \(y>2\), the coefficients \(240\sigma_3(n)\le240\cdot16^{n-1}\) of
\(E_4\) give \(|E_4-1|<1/40\), hence \(|j|>(4|Q|)^{-1}\) and
\(2\pi y<\log|j|+\log4\). If \(y\le2\), then \(2\pi y<13\).
Finally, \(-6\log y<18/17\) and \(\log B+\log\max(1,|j|)=h\). The numerical
details are in Appendix~\ref{app:constants}.
\end{proof}

\begin{lemma}\label{lem:height-floor}
One has \(p\le600h\). Consequently
\begin{equation}\label{eq:height-budget}
 \frac{12\hp}h\le1+\frac{12000}p,\qquad
 \frac{\log p+\log(2+h)}h\le\frac{1200\log p}p .
\end{equation}
\end{lemma}

\begin{proof}
If \(B>1\), then \(B\ge2^p\) by Lemma~\ref{lem:den}, so
\(h\ge p\log2>p/600\).

Suppose \(B=1\). Le Fourn's isogeny estimate
\cite[th.~4.2 in the arXiv version]{LeFourn} applies over \(\Q\), with one
Cartan prime and no Borel prime, and gives
\[
 p^2/4\le10^7\bigl(\max(h_{\rm LF},985)+4\log2\bigr)^2 .
\]
Here \(h_{\rm LF}\) is the height used in \cite{LeFourn}. By the
normalization after \cite[(7)]{LeFourn} and \cite[\S2.3]{GRperiod}, one has
\(h_{\rm LF}=\hf-\frac12\log\pi\le\hf+1\).

The displayed inequality gives \(p<6400(\max(h_{\rm LF},985)+3)\). Since
\(p>p_\ast>6400\cdot988\), this forces \(h_{\rm LF}>985\), and then
\eqref{eq:height-upper} gives \(h>3p/1600-68\ge p/600\).

The first inequality in \eqref{eq:height-budget} follows from
\eqref{eq:height-upper}. The second holds because \(\log(2+x)/x\) decreases
and \(2+p/600\le p\).
\end{proof}

\begin{remark}
Le Fourn's estimate is used only through the inequality \(p\le600h\) in the
case \(B=1\). For the first part of Theorem~\ref{thm:main} and for
Theorem~\ref{thm:abc}, any bound \(p\le Ch^{\kappa}\) with absolute constants
\(C\) and \(\kappa\) would do: the thresholds change, but the constant \(c\)
does not. The explicit constants \(499/500\) and \(600000\) use the linear
bound.
\end{remark}

\section{Inertia and the radical}\label{sec:inertia}

\subsection{The radical count}\label{sec:radcount}

For a prime \(q\nmid6p\), let \(I(q)\subset N_p\) be the image of an
inertia group at \(q\); it is well defined up to conjugation. Put
\begin{align*}
 \mathcal S_3&=\{q\nmid6p:\ v_q(j)>0,\ 3\nmid v_q(j)\},\\
 \mathcal S_4&=\{q\nmid6p:\ v_q(j-1728)>0,\ v_q(j-1728)\ \text{odd}\}.
\end{align*}
Let \(\mathcal S_{4,{\rm lin}}\) be the set of \(q\in\mathcal S_4\) such
that \(I(q)\subset C_p\), and \(\mathcal S_{\rm anti}\) its complement in
\(\mathcal S_4\). Put
\[
 S_3=\prod_{q\in\mathcal S_3}q,\qquad
 S_{4,{\rm lin}}=\prod_{q\in\mathcal S_{4,{\rm lin}}}q,\qquad
 W=\sum_{q\in\mathcal S_{\rm anti}}v_q(j-1728)\log q .
\]
These do not depend on the choice of inertia groups, since \(C_p\) is
normal in \(N_p\).

\begin{proposition}\label{prop:radcount}
One has
\begin{equation}\label{eq:rad-split}
 \log R\le\Bigl(\frac56+\frac1p\Bigr)h+\frac23\log S_3
 +\frac12\log S_{4,{\rm lin}}+\frac12W+\log(6p)+\frac12\log1729 .
\end{equation}
\end{proposition}

\begin{proof}
The primes \(2\), \(3\) and \(p\) contribute at most \(\log(6p)\). Away from
\(6\), the integers \(A\), \(B\) and \(T\) have disjoint supports, since
\(\gcd(A,B)=1\) and \(T=A-1728B\). Let \(q\nmid6p\).
If \(q\mid B\), then \(v_q(B)\ge p\) by Lemma~\ref{lem:den}, so
\(\log q\le v_q(B)\log q/p\). If \(q\mid A\), then
\(\log q\le\frac13v_q(A)\log q\), except when \(q\in\mathcal S_3\), where we
add \(\frac23\log q\). If \(q\mid T\), then \(\log q\le\frac12v_q(T)\log q\),
except when \(q\in\mathcal S_4\), where we add \(\frac12\log q\); for
\(q\in\mathcal S_{\rm anti}\) we bound this addition by
\(\frac12v_q(T)\log q\).
Summing, and using \(\log B\le h\), \(\log|A|\le h\) and
\(|T|\le1729e^h\), we obtain \eqref{eq:rad-split}.
\end{proof}

\subsection{Proximity to complex multiplication}\label{sec:proximity}

At a prime of \(\mathcal S_3\cup\mathcal S_4\), the curve \(E\) has
potentially good reduction with extra automorphisms. The next proposition
says how much of this survives in the action of inertia on \(E[p]\).

\begin{proposition}\label{prop:depth}
Let \(q\nmid6p\).
\begin{enumerate}
\item[(i)] If \(q\in\mathcal S_3\), the group \(I(q)\) is cyclic of order
\(e=3\) or \(6\). If \(q\in\mathcal S_4\), it is cyclic of order \(e=4\).
In both cases \(I(q)\subset\SL(E[p])\). For every other \(q\nmid6p\), one
has \(I(q)\subset\{\pm1\}\).
\item[(ii)] Let \(q\in\mathcal S_3\cup\mathcal S_4\) and \(\gamma\in I(q)\).
Let \(\cO_t\) be the ring obtained from the integers of the maximal
unramified extension of \(\Q_q\) by adjoining \(t\) with \(t^e=q\). Then
\(E\) has a good model over \(\cO_t\), and, modulo \(t^{m_q}\), the graph of
\(\gamma\) on its \(p\)-torsion is contained in the graph of a group
automorphism. Here
\[
 m_q/e=v_q(j)/3\quad(q\in\mathcal S_3),\qquad
 m_q/e=v_q(j-1728)/2\quad(q\in\mathcal S_4).
\]
\end{enumerate}
\end{proposition}

We call \(m_q/e\) the \emph{depth} of proximity at \(q\).

\begin{proof}
If \(v_q(j)<0\), then \(p\mid v_q(j)\) by Lemma~\ref{lem:den}. The unipotent
part of inertia then acts trivially on \(E[p]\), and only the sign of the
quadratic twist remains. Suppose from now on that \(v_q(j)\ge0\), and take a
minimal equation \(y^2=x^3+a_4x+a_6\), with \(n=v_q(\Delta)\). The formulas
for \(\Delta\), \(j\) and \(j-1728\), together with the integrality of \(j\)
and \(j-1728\), give
\begin{gather*}
 n=\min(3v_q(a_4),2v_q(a_6)),\\
 v_q(j)=3v_q(a_4)-n,\qquad v_q(j-1728)=2v_q(a_6)-n,
\end{gather*}
and minimality gives \(n\in\{0,2,3,4,6,8,9,10\}\).

(a) \emph{A good model.} Let \(\cO_0\) be the ring of integers of
\(\Q_q^{\rm ur}\). Put \(e=12/\gcd(12,n)\) and \(u=en/12\), and let
\(\cO_t=\cO_0[t]\) with \(t^e=q\); this is a strictly henselian discrete
valuation ring with uniformizer \(t\). The substitution \(x=t^{2u}X\),
\(y=t^{3u}Y\) gives the equation
\[
 Y^2=X^3+A_4X+A_6,\qquad A_i=t^{-iu}a_i,
\]
whose discriminant is a unit. Let \(\mathcal E_t\) be the corresponding
elliptic scheme. Since \(p\) is invertible, \(\mathcal E_t[p]\) is finite
\'etale and constant over \(\cO_t\) \cite[Tag~04GK]{Stacks}.

(b) \emph{The action of inertia.} Let \(\tau\) be the generator of
\(\Gal(\Q_q^{\rm ur}(t)/\Q_q^{\rm ur})\) with \(\tau(t)=\zeta_et\). Since
\(\tau(A_i)=\zeta_e^{-iu}A_i\), the map
\(a_\tau(X,Y)=(\zeta_e^{2u}X,\zeta_e^{3u}Y)\) is an isomorphism from the
\(\tau\)-conjugate model to \(\mathcal E_t\). It preserves the origin, and
the Galois action on a torsion section is
\[
 (X(\tau P),Y(\tau P))=a_\tau\bigl(\tau X(P),\tau Y(P)\bigr).
\]
On the special fibre, \(\tau\) acts trivially on the residue field, and the
reduction of \(a_\tau\) has order \(e\), because \(\gcd(e,u)=1\). A
nontrivial power of it has at most four fixed points, so inertia acts
faithfully on \(E[p]\) through a cyclic group of order \(e\). This group
lies in \(\SL(E[p])\) by the Weil pairing. The formulas for \(v_q(j)\) and
\(v_q(j-1728)\) show that \(3\mid e\) exactly when \(q\in\mathcal S_3\),
that \(e=4\) exactly when \(q\in\mathcal S_4\), and that \(e\le2\)
otherwise. This proves (i).

(c) \emph{Comparison with a curve with complex multiplication.}
\begin{itemize}
\item If \(q\in\mathcal S_3\), then \(v_t(A_4)=ev_q(j)/3=m_q\), and
\(A_6=q^{-n/2}a_6\) is a unit of \(\cO_0\). Let \(\mathcal E_0/\cO_0\) be
the curve \(Y^2=X^3+A_6\).
\item If \(q\in\mathcal S_4\), then \(v_t(A_6)=ev_q(j-1728)/2=m_q\), and
\(A_4=q^{-n/3}a_4\) is a unit. Let \(\mathcal E_0\) be the curve
\(Y^2=X^3+A_4X\).
\end{itemize}
Put \(S=\cO_t/(t^{m_q})\). The equations of \(\mathcal E_t\) and
\(\mathcal E_0\) agree over \(S\), so the two curves are isomorphic over
\(S\), and so are their \(p\)-torsion group schemes. The \(p\)-torsion of
\(\mathcal E_0\) is constant with sections defined over \(\cO_0\). Hence
\(\tau\) acts trivially on its sections, and only \(a_\tau\) remains. Since
\(\zeta_e^{6u}=1\) in the first case and \(\zeta_e^{4u}=1\) in the second,
\(a_\tau\) is an automorphism of \(\mathcal E_0\times S\). Taking the power
of \(a_\tau\) that represents \(\gamma\) gives (ii).

These constructions descend to the extension \(t^e=q\) of a finite
unramified extension of \(\Q_q\). Replacing \(t\) by another \(e\)-th root
of \(q\) changes them by a unit change of coordinates, which preserves the
ideal \((t^{m_q})\).
\end{proof}

\subsection{The weights of the graphs}\label{sec:weights}

By Lemma~\ref{lem:group} and Proposition~\ref{prop:depth}, the inertia
element at a prime of \(\mathcal S_3\cup\mathcal S_4\) is of one of three
types:
(a) linear of order three, or its negative, of order six; (b) linear of
order four; (c) antilinear, hence of order four.
Fix a determinant-one element \(\gamma\) of one of these types. For
\(q\nmid6p\), let \(\theta_q\) be the proportion of the \(N_p\)-conjugates
of \(\gamma\) that lie in \(I(q)\). The nonzero weights are as follows:
\[
\begin{array}{c|c|c|c}
 \gamma & q & \theta_q & m_q/e\\ \hline
 \text{linear of order }3 &\mathcal{S}_3&1&v_q(j)/3\\
 \text{linear of order }4 &\mathcal{S}_{4,{\rm lin}}&1&v_q(j-1728)/2\\
 \text{antilinear} &\mathcal{S}_{\rm anti}&2/(p+1)&v_q(j-1728)/2
\end{array}
\]
Indeed, \(T_p\) is cyclic and \(\iota\) inverts it, so a linear \(\gamma\)
has only the two conjugates \(\gamma^{\pm1}\), and both lie in the cyclic
group \(I(q)\). An antilinear \(\gamma\) has the \(p+1\) conjugates of
Lemma~\ref{lem:group}(ii), and an antilinear inertia group
\(\{\pm1,\pm g\}\) contains exactly two of them.

\begin{remarks}
1) By Lemma~\ref{lem:group}(iii), \(S_3=1\) unless \(p\equiv2\pmod3\), and
\(S_{4,{\rm lin}}=1\) unless \(p\equiv3\pmod4\). The antilinear type occurs
for every \(p\).

2) The weight \(2/(p+1)\) is the reason why \(W\), unlike \(\log S_3\) and
\(\log S_{4,{\rm lin}}\), is not \(O(h/p)\) in Theorem~\ref{thm:inertia}.
\end{remarks}

\section{A zero estimate on \(E\times E\)}\label{sec:injectivity}

This is the only place where the absence of complex multiplication is used.
It enters through \(\End(E)=\Z\), which makes \(\NS(E\times E)\) the lattice
of symmetric integral \(2\times2\) matrices (Lemma~\ref{lem:descent-matrix}).

\subsection{The evaluation map}\label{sec:evmap}

Put \(X=E\times E\). Let \(D_i\) be the inverse image of the origin under the
\(i\)-th projection, and \(L_0=\cO_X(D_1+D_2)\). Let \(\omega\) be the line
of invariant differentials of \(E\), regarded as a constant line, and put
\(L_d=L_0^{\otimes d}\otimes\omega^{\otimes2d}\). For \(\gamma\) of one of
the types of n\textsuperscript{o}~\ref{sec:weights}, put
\(\Gamma_\gamma=\{(P,\gamma P):P\in E[p]\}\). It is a subgroup of \(X\) of
order \(p^2\).

Let \(K\) be a field over which \(E[p]\) is rational. Evaluating a section,
together with its Taylor coefficients of order less than \(k\), at the
points of \(\Gamma_\gamma\) gives a map
\begin{equation}\label{eq:ev}
 \ev\colon H^0(X_K,L_d)\to J=\bigoplus_{x\in\Gamma_\gamma}
 (L_d)_x/\mathfrak m_x^k(L_d)_x ,
\end{equation}
where \((L_d)_x\) is the stalk at \(x\). The source has dimension \(d^2\),
and the target dimension \(p^2k(k+1)/2\).

\subsection{Divisors on the quotient by a graph}

We identify \(X\) with its dual by the product polarization, and we work
over \(\overline\Q\).

\begin{lemma}\label{lem:descent-matrix}
Let \(\gamma\in\SL(E[p])\) be nonscalar, and let
\(\pi\colon X\to Y=X/\Gamma_\gamma\).
\begin{enumerate}
\item[(i)] The map \(M\mapsto\phi_M\), \(\phi_M(x)=t_x^*M\otimes M^{-1}\),
identifies \(\NS(X)\) with the symmetric integral \(2\times2\) matrices. The
class with matrix \(\bigl(\begin{smallmatrix}a&b\\ b&c\end{smallmatrix}\bigr)\)
has self-intersection \(2(ac-b^2)\).
\item[(ii)] Every line bundle pulled back from \(Y\) has a matrix of the form
\(p\bigl(\begin{smallmatrix}u&v\\ v&w\end{smallmatrix}\bigr)\) with
\(u+w+v\tr\gamma\equiv0\pmod p\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The map \(\phi_M\) is a homomorphism \(X\to X^\vee\) by the theorem of
the square, and \(M\mapsto\phi_M\) has kernel \(\operatorname{Pic}^0(X)\). The
family of bundles defining \(\phi_M\) is symmetric in the two factors, so
\(\phi_M^\vee=\phi_M\) \cite[\S13]{Mumford}. Since \(\End(E)=\Z\), one has
\(\End(X)=M_2(\Z)\), and duality becomes transposition. So \(\phi_M\) is a
symmetric integral matrix.

Since \(\phi_{f^*M}=f^\vee\phi_Mf\), the divisors \(D_1\), \(D_2\) and
\({\rm add}^*[0]\) have the matrices
\(\bigl(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\bigr)\),
\(\bigl(\begin{smallmatrix}0&0\\0&1\end{smallmatrix}\bigr)\) and
\(\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)\), which form a
basis. These three elliptic curves have self-intersection zero and meet
pairwise transversally in one point. The class with matrix
\(\bigl(\begin{smallmatrix}a&b\\ b&c\end{smallmatrix}\bigr)\) is
\((a-b)D_1+(c-b)D_2+b\,{\rm add}^*[0]\), and its square is \(2(ac-b^2)\).

(ii) Let \(M=\pi^*M'\), with matrix
\(\bigl(\begin{smallmatrix}a&b\\ b&c\end{smallmatrix}\bigr)\). Since
\(\pi\circ t_z=\pi\) for \(z\in\Gamma_\gamma\), the map \(\phi_M\) vanishes on
\(\Gamma_\gamma\). So \(a+b\gamma=b+c\gamma=0\) on \(E[p]\). As \(1\) and
\(\gamma\) are linearly independent over \(\F_p\), the integers \(a\), \(b\)
and \(c\) are divisible by \(p\).

The congruence comes from the theta group. For a line bundle \(M_1\) and a
translation \(t_z\) preserving its class, a \emph{lift} of \(t_z\) is an
isomorphism \(M_1\to t_z^*M_1\). Two lifts commute up to a scalar that does
not depend on the choices. This scalar is alternating and bimultiplicative,
it is multiplicative in \(M_1\), and it is compatible with pullbacks.

For \(M_1=\cO_E(p[0])\) we compute it on
\(E(\C)=\C/(\Z+\tau\Z)\), with \(x=e^{2\pi iz}\) and \(Q=e^{2\pi i\tau}\).
The factor of automorphy of \(\cO_E([0])\) is \(-x^{-1}\) under
\(x\mapsto Qx\) (Appendix~\ref{sec:theta}). Translation by
\(P=(i+j\tau)/p\) multiplies \(x\) by \(\eta_P=\zeta_p^iQ^{j/p}\), and
multiplication by \(x^{-j}\) is a lift, because \(\eta_P^{-p}=Q^{-j}\). For
\(P'=(i'+j'\tau)/p\), the two composites differ by
\(\eta_P^{-j'}\eta_{P'}^{j}=\zeta_p^{\,i'j-ij'}\). Hence the commutator is
\(e_p^{-1}\), where \(e_p(P,P')=\zeta_p^{ij'-i'j}\) is the Weil pairing.

Modulo \(\operatorname{Pic}^0(X)\), the bundle \(M\) is the product of
\(\operatorname{pr}_1^*\cO_E(p[0])\), \(\operatorname{pr}_2^*\cO_E(p[0])\)
and \({\rm add}^*\cO_E(p[0])\), with exponents \(u-v\), \(w-v\) and \(v\).
The correction is the \(p\)-th power of a translation-invariant bundle, so
its commutators on \(X[p]\) are trivial. On \(\Gamma_\gamma\) the three
pullbacks are given by \(1\), \(\gamma\) and \(1+\gamma\), so the commutator
there is \(e_p^{-1}\) raised to the power
\[
 (u-v)+(w-v)\det\gamma+v\det(1+\gamma)=u+w+v\tr\gamma .
\]
On the other hand, the identity \(\pi\circ t_z=\pi\) gives canonical lifts to
\(\pi^*M'\) that compose correctly, so this commutator is \(1\). Since
\(e_p\) takes primitive \(p\)-th roots of unity as values, \(p\) divides
\(u+w+v\tr\gamma\).
\end{proof}

\subsection{Injectivity}

\begin{proposition}\label{prop:injectivity}
If \(d<k(p/\sqrt2-3/2)\), the map \eqref{eq:ev} is injective.
\end{proposition}

\begin{proof}
Let \(\pi\colon X\to Y=X/\Gamma_\gamma\), and let \(s\in\{-1,0\}\) represent
\(\tr\gamma\). We first bound the degree of a curve on \(Y\) in terms of its
multiplicity at the origin.

Let \(D\subset Y\) be an integral curve, and write the matrix of \(\pi^*D\)
as in Lemma~\ref{lem:descent-matrix}(ii).
\begin{itemize}
\item Intersecting \(\pi^*D\) with translates of the elliptic curves of
rational slope shows that
\(\bigl(\begin{smallmatrix}u&v\\ v&w\end{smallmatrix}\bigr)\) is positive
semidefinite.
\item Its trace \(\nu=u+w\) is positive, so \(|v|\le\nu/2\) and
\(0<\nu+sv\le3\nu/2\).
\item The congruence gives \(\nu+sv\ge p\), hence \(\nu\ge2p/3\).
\end{itemize}

Factor \([p]=\psi\circ\pi\), and put \(M_Y=\psi^*L_0\). Since
\(\pi^*M_Y=[p]^*L_0\) has class \(p^2L_0\) and \(\deg\pi=p^2\), one has
\[
 M_Y\cdot D=p\nu,\qquad D^2=2(uw-v^2)\le\nu^2/2 .
\]
Let \(\mu=\mult_0D\ge1\). The strict transform of \(D\) on the blowup at the
origin has arithmetic genus \(1+\frac12(D^2-\mu(\mu-1))\). An abelian
surface contains no rational curve, so this genus is at least one, and
\(D^2\ge\mu(\mu-1)\). Hence \(M_Y\cdot D\ge\sqrt2p(\mu-1)\). Combining this
with \(M_Y\cdot D\ge2p^2/3\), according as \(\mu\) is larger or smaller
than \(\sqrt2p/3\), we get
\begin{equation}\label{eq:mult-bound}
 M_Y\cdot D\ge(\sqrt2p-3)\mult_0D
\end{equation}
for every effective divisor \(D\) on \(Y\).

Now let a nonzero section of \(L_d\) lie in the kernel of \eqref{eq:ev}, and
let \(D'\) be its divisor. Since \(\pi\) is \'etale, the multiplicities of
\(D'\) at the \(p^2\) points of \(\Gamma_\gamma\) add up in \(\pi_*D'\), so
\(\mult_0(\pi_*D')\ge kp^2\). On the other hand,
\(M_Y\cdot\pi_*D'=\pi^*M_Y\cdot D'=2dp^2\). By \eqref{eq:mult-bound},
\(2dp^2\ge(\sqrt2p-3)kp^2\), which contradicts the hypothesis on \(d\).
\end{proof}

\begin{remarks}
1) Since the source of \eqref{eq:ev} has dimension \(d^2\) and the target
dimension \(p^2k(k+1)/2\), injectivity forces \(d\le kp/\sqrt2\) for large
\(k\). The range of Proposition~\ref{prop:injectivity} is therefore optimal
up to lower order terms.

2) Some hypothesis on \(E\) is necessary. If \(E\) had an automorphism
\(\alpha\) inducing \(\gamma\), then \(\Gamma_\gamma\) would lie on the
curve \(\{(P,\alpha P)\}\), whose degree with respect to \(D_1+D_2\) is
\(1+\deg\alpha\).
\end{remarks}

\section{Divisibility at the primes of proximity}\label{sec:index}

\subsection{A lifting lemma}

\begin{lemma}\label{lem:lift}
Let \(\mathcal X\) be proper and flat over a discrete valuation ring with
uniformizer \(t\), and let \(i\colon X_s\to\mathcal X\) be the special fibre.
Let \(\cI\) be an ideal of \(\cO_{\mathcal X}\) containing \(t^m\), equal to
\(\cO_{\mathcal X}\) away from an effective Cartier divisor \(Z\subset X_s\),
and of the form \((t^m,g)\) along \(Z\), where \(\bar g\) is a local equation
of \(Z\).
Let \(\mathcal L\) be a line bundle on \(\mathcal X\) and \(b\ge0\). If
\(H^1(X_s,\mathcal L_s(-jZ))=0\) for \(0\le j\le b\), the reduction map
\(H^0(\mathcal X,\cI^b\mathcal L)\to H^0(X_s,\mathcal L_s(-bZ))\) is
surjective.
\end{lemma}

\begin{proof}
For \(0\le a\le mb\), put \(\mathcal F_a=(\cI^b:t^a)\mathcal L\).

Locally along \(Z\), the ideal \(\cI^b:t^a\) is generated by the elements
\[
 t^{\max(m(b-j)-a,\,0)}g^j\qquad(0\le j\le b).
\]
This holds for \(a=0\). To pass
from \(a\) to \(a+1\), take a combination of these generators that is
divisible by \(t\), and group the terms of \(t\)-exponent zero into one
multiple of the lowest power of \(g\) that occurs. Since \(\bar g\) is a
nonzerodivisor on \(X_s\), the multiplier is divisible by \(t\), and the
other terms lose one power of \(t\).

It follows that the image of \(\mathcal F_a\) in \(i_*\mathcal L_s\) is
\(i_*\mathcal L_s(-(b-\lfloor a/m\rfloor)Z)\). Since the kernel is
\(t\mathcal F_{a+1}\), we get exact sequences
\begin{equation}\label{eq:colon-sequence}
 0\to\mathcal F_{a+1}\xrightarrow{t}\mathcal F_a\to
 i_*\mathcal L_s\bigl(-(b-\lfloor a/m\rfloor)Z\bigr)\to0\qquad(0\le a<mb).
\end{equation}
The first two terms are flat over the base, being subsheaves of
\(\mathcal L\); the third is supported on the special fibre.

For \(a=mb\) one has \(\mathcal F_{mb}=\mathcal L\). The sequence
\(0\to\mathcal L\xrightarrow t\mathcal L\to i_*\mathcal L_s\to0\) and the
hypothesis for \(j=0\) show that \(t\) is surjective on
\(H^1(\mathcal X,\mathcal L)\). This module is finite, so it vanishes by
Nakayama's lemma.

For every \(a\), descending induction on \(a\) using
\eqref{eq:colon-sequence} and the hypothesis shows that the map
\[
 H^0(\mathcal X,\mathcal F_a)\to
 H^0\bigl(X_s,\mathcal L_s(-(b-\lfloor a/m\rfloor)Z)\bigr)
\]
is surjective and that \(H^1(\mathcal X,\mathcal F_a)=0\). The case \(a=0\)
is the lemma.
\end{proof}

The colon ideals commute with flat base change, since \(\cI^b:t^a\) is the
kernel of the map \(\cO_{\mathcal X}\to\cO_{\mathcal X}/\cI^b\),
\(f\mapsto t^af\). The
statements above therefore remain valid after a flat extension of the base.

\subsection{The Smith exponents}

Let \(\mathcal E\) be the good model of \(E\) over a discrete valuation ring
with uniformizer \(t\), and put \(\mathcal X=\mathcal E\times\mathcal E\).
Let \(\mathcal L_d\) be the extension of \(L_d\) defined by the zero sections
and the lattice of minimal differentials. The source of \eqref{eq:ev} has
the lattice \(H^0(\mathcal X,\mathcal L_d)\), and the target has the direct
sum of the jets of \(\mathcal L_d\) along the individual torsion sections.
The Smith exponents of \(\ev\) are taken with respect to these lattices.

We use them through the following elementary fact.

(\(\ast\)) \emph{Let \(V'\) be a sublattice of the source whose reduction has
dimension \(r\), and suppose that \(\ev(V')\) lies in \(t^l\) times the
target lattice. Then at least \(r\) Smith exponents are \(\ge l\).}

Indeed, in Smith bases every vector of \(V'\) has its coordinates divisible
by \(t\) at the indices whose exponent is less than \(l\).

\begin{proposition}\label{prop:index}
Assume that the points of \(\Gamma_\gamma\) are rational and lie, modulo
\(t^m\), on the graph of a group automorphism \(a\). Assume also that \(d\)
is even, that \(2k\le d\), and that \eqref{eq:ev} is injective on the
generic fibre.
Then the Smith exponents of \(\ev\) add up to at least \(mH_k(d)\), where
\[
 H_k(d)=\sum_{k\le b<d/2}(d^2-2bd)\qquad\text{satisfies}\qquad
 \frac{H_k(d)}{d^2}\ge\frac d4-k .
\]
\end{proposition}

\begin{proof}
Over the truncated base, the graph of \(a\) is the inverse image of the zero
section under the smooth map \((P,Q)\mapsto Q-a(P)\). Its ideal \(\cI\) is
therefore as in Lemma~\ref{lem:lift}, with \(Z\) the graph of the reduction
of \(a\).

\emph{The special fibre.} For \(0\le j<d/2\), the bundle
\((\mathcal L_d)_s(-jZ)\) is ample, has vanishing higher cohomology, and has
\(d^2-2jd\) sections.
The automorphism \((P,Q)\mapsto(P,a^{-1}Q)\) preserves \(D_1+D_2\) and takes
\(Z\) to the diagonal. In these coordinates the class is
\((d-2j)(D_1+D_2)+j\,{\rm add}^*[0]\), which is ample with self-intersection
\(2(d^2-2jd)\). The bundle is symmetric. For \(N\) prime to the residue
characteristic, \([N]^*\) is injective on cohomology, and by the theorem of
the cube it replaces the bundle by its \(N^2\)-th power; Serre vanishing
then kills the higher cohomology, and Riemann--Roch gives the number of
sections.

\emph{The lattices.} By Lemma~\ref{lem:lift} with \(b=0\), the reduction of
the source lattice is \(H^0(X_s,(\mathcal L_d)_s)\). Each jet lattice is
free, since \(\cJ_x^i/\cJ_x^{i+1}\simeq\operatorname{Sym}^i(\cJ_x/\cJ_x^2)\)
along a smooth section. This holds even when two sections have the same
reduction.

\emph{Divisibility.} At each evaluation section one has
\(\cI\subset(t^m)+\cJ_x\), hence
\(\cI^b\subset\sum_{j\le b}t^{m(b-j)}\cJ_x^j\). Modulo \(\cJ_x^k\), only the
terms with \(j<k\) survive. So, for \(b\ge k\), the image of
\(\cI^b\mathcal L_d\) is divisible by \(t^{m(b-k+1)}\).

By Lemma~\ref{lem:lift}, the reductions of these sections span a space of
dimension \(d^2-2bd\). By (\(\ast\)), at least \(d^2-2bd\) exponents are
\(\ge l\) for every \(l\) with \(m(b-k)<l\le m(b-k+1)\). These intervals
are disjoint for \(k\le b<d/2\), which gives the bound \(mH_k(d)\).

Finally, with \(N=d/2\) one has \(H_k(d)=d(N-k)(N-k+1)\ge d(N-k)^2\), hence
the inequality \(H_k(d)/d^2\ge d/4-k\).
\end{proof}

\section{The degree of the source}\label{sec:keyformula}

\subsection{Norms}\label{sec:norms}

Let \(K\) be a number field over which \(E\) has good or split
multiplicative reduction at every finite place. Put
\[
 L=\cO_E([0])\otimes\omega,\qquad V_d=H^0(E,L^{\otimes d}),
\]
so that \(H^0(X,L_d)=V_d\otimes V_d\). The fibre of \(L\) at the origin is
trivialized by the duality between the tangent and cotangent lines. We
norm \(L\) and \(V_d\) as follows:
by the smooth model at a good place; by the theta metric \eqref{eq:metric}
and the supremum norm at a split multiplicative place; and by the metric of
invariant curvature and the \(L^2\) norm for the Haar probability measure at
an archimedean place.
The last two are defined in Appendix~\ref{sec:theta}. The line \(\omega\)
has the norms of n\textsuperscript{o}~\ref{sec:heights}.

For a normed line \(M\) over \(K\) and \(0\ne s\in M\), put
\[
 \ndeg M=-\sum_vn_v\log\|s\|_v,
\]
where \(n_v=[K_v:\Q_q]/[K:\Q]\) at a place
\(v\mid q\) normalized by \(|q|_v=q^{-1}\), and each complex embedding has
weight \(1/[K:\Q]\). By the product formula this does not depend on \(s\),
and \(\ndeg\omega=\hf(E)\).

\subsection{The degree formula}

Put \(b_d=1+d(d-1)/2\) and \(e_d=(d^2+2)/24\), and let \(\Delta(E,\alpha)\)
be the discriminant relative to an invariant differential \(\alpha\).

\begin{proposition}\label{prop:theta-metrics}
\begin{enumerate}
\item[(i)] For \(n\ge1\), the rigidified isomorphism
\([n]^*L\simeq L^{\otimes n^2}\) is an isometry at every place. In
particular,
\begin{equation}\label{eq:torsion-degree}
 \ndeg L(P)=0\qquad\text{for every torsion point }P\in E(K).
\end{equation}
For \(P_1,\ldots,P_d\in E\) with sum \(S\), the rigidified isomorphism
\begin{equation}\label{eq:line}
 \bigotimes_iL(P_i)^{\otimes d}\simeq L(S)\otimes\bigotimes_{i<j}L(P_i-P_j)
\end{equation}
is an isometry.
\item[(ii)] Dividing the evaluation determinant by the canonical sections of
\(\cO_E([0])\) at \(S\) and at the differences gives an isomorphism
\(\det V_d\simeq\omega^{\otimes b_d}\). If \(D_\alpha\) corresponds to
\(\alpha^{b_d}\) and \(d\) is even, then
\[
 \|D_\alpha\|_v=|\Delta(E,\alpha)|_v^{-e_d}\|\alpha\|_v^{-d/2}\times
 \begin{cases}1,& v\ \text{finite},\\ (2\pi/d)^{d/4},& v\ \text{archimedean}.\end{cases}
\]
\end{enumerate}
Consequently, for even \(d>0\),
\begin{equation}\label{eq:degree}
 \ndeg\det H^0(X,L_d)=d^2\Bigl(-\hf(E)+\frac12\log\frac d{2\pi}\Bigr).
\end{equation}
\end{proposition}

The proof is given in Appendix~\ref{sec:theta}. It evaluates a theta basis
on a vertical grid of the Tate curve at the multiplicative places, and on a
horizontal Fourier grid at the archimedean places.

\begin{remark}
The formula \(\ndeg\det V_d=-\frac d2\hf(E)+\frac d4\log\frac d{2\pi}\) has
the shape of Moret-Bailly's key formula \cite{MoretBailly}. We prove it
directly because the explicit norms are also needed for the derivatives in
n\textsuperscript{o}~\ref{sec:proof-global}.
\end{remark}

\section{The product formula}\label{sec:comparison}

\subsection{A filtered determinant}

\begin{lemma}\label{lem:filtered-det}
Let \(f\colon V\to J\) be an injective map of vector spaces over a number
field \(K\), with \(n=\dim V\). Let \(J\) carry a full decreasing flag
\(J=F_1\supset F_2\supset\cdots\supset F_N\supset F_{N+1}=0\) over \(K\), with
successive quotients \(G_i=F_i/F_{i+1}\) of dimension one, and give \(V\) and \(J\) the
following norms:
\begin{enumerate}
\item[(a)] at a set \(S\) of finite places, lattice norms for which \(f\) is
integral, and on the \(G_i\) the norms of the saturated flag; let \(s_v\)
be the sum of the Smith exponents of \(f\) at \(v\), and \(\varpi_v\) a
uniformizer;
\item[(b)] at the other finite places, weighted maximum norms, that of \(J\)
in a basis adapted to the flag, with \(f\) contractive, and on the \(G_i\)
the quotient norms;
\item[(c)] at the archimedean places, Hermitian norms, and on the \(G_i\) the
quotient norms.
\end{enumerate}
Assume that the norms come from algebraic lattices at almost all places.
Then there are indices \(i_1<\cdots<i_n\) and a nonzero map
\(s\colon\det V\to G=G_{i_1}\otimes\cdots\otimes G_{i_n}\) such that
\begin{equation}\label{eq:degree-comparison}
 \sum_{v\in S}n_vs_v\bigl(-\log|\varpi_v|_v\bigr)\le
 \ndeg G-\ndeg\det V+n\operatorname{Avg}_\sigma\log\|f_\sigma\| .
\end{equation}
\end{lemma}

The point is that one and the same map \(s\) is estimated at every place.
This is what allows divisibilities at many primes to be added.

\begin{proof}
Choose a basis \((e_i)\) of \(J\) adapted to the flag, that is, with
\(F_i=\langle e_i,\ldots,e_N\rangle\), and order the increasing \(n\)-tuples \(I\) lexicographically. The span \(W_I\) of the
wedges \(e_{I'}\), \(I'\ge I\), does not depend on the adapted basis. The
quotient of \(W_I\) by the next term is
\(G_{i_1}\otimes\cdots\otimes G_{i_n}\). Take the largest \(I\) with
\(\bigwedge^nf(\det V)\subset W_I\), and let \(s\) be the projection to this
quotient. It is nonzero and defined over \(K\).

At a place of \(S\), lifting generators of the saturated flag gives an
adapted integral basis. By Smith normal form, \(\bigwedge^nf\) maps a
generator of the source into \(\varpi_v^{s_v}\) times the target lattice,
inside \(W_I\). Hence \(\|s\|_v\le|\varpi_v|_v^{s_v}\). At the other finite
places, minors of a contraction are bounded by the product weights, so
\(\|s\|_v\le1\). At an archimedean place, projection along an orthonormal
adapted basis is orthogonal, so \(\|s\|_\sigma\le\|f_\sigma\|^n\).

The product formula for the nonzero vector
\(s\in G\otimes(\det V)^{-1}\) reads
\(-\sum_{v\ \rm finite}n_v\log\|s\|_v=\ndeg G-\ndeg\det V
+\operatorname{Avg}_\sigma\log\|s\|_\sigma\). The local bounds give
\eqref{eq:degree-comparison}.
\end{proof}

\subsection{The global inequality}\label{sec:global}

Put
\begin{gather*}
 \Sigma_{k,a}=\sum_{i=a+1}^{k-1}(i-a)(i+1),\\
 C_k=2+\frac12\log\binom{k+3}4+\frac{k+1}2\bigl(1+\log(16\max(k,2))\bigr).
\end{gather*}

\begin{proposition}\label{prop:global}
Let \(\gamma\) be of one of the three types of
n\textsuperscript{o}~\ref{sec:weights}. Let \(k\ge1\) and \(0\le a<k\) be
integers, and let \(d\) be an even integer with
\(2k\le d<k(p/\sqrt2-3/2)\) and \(d\le kp\). Then
\begin{equation}\label{eq:global}
 \frac{H_k(d)}{d^2}\sum_q\theta_q\frac{m_q}e\log q\le
 \Bigl(1+a+\frac{p^2\Sigma_{k,a}}{d^2}\Bigr)\hp+C_k\bigl(\log p+\log(2+h)\bigr),
\end{equation}
where \(q\) runs over the set of primes attached to the type of \(\gamma\).
\end{proposition}

On the right:
\begin{itemize}
\item \(1\) comes from the degree of the source;
\item \(a+p^2\Sigma_{k,a}/d^2\) comes from the degrees of the derivatives;
\item the last term comes from the archimedean norm.
\end{itemize}

\subsection{Proof of Proposition~\ref{prop:global}}\label{sec:proof-global}

Let \(K/\Q\) be a finite Galois extension over which \(E[p]\) is rational and
\(E\) has semistable reduction, split at the multiplicative places. Put
\(V=H^0(X_K,L_d)\) and \(n=d^2\). By Proposition~\ref{prop:injectivity},
\(\ev\colon V\to J\) is injective.

(a) \emph{The flag.} In order \(i<k\), the graded piece of \(J\) at a point
\(x\) is \(L_d(x)\otimes\operatorname{Sym}^i(\omega\oplus\omega)\), where
translation identifies the cotangent space with \(\omega\oplus\omega\). It
therefore splits into \(i+1\) monomial lines, and \(J\) has \(p^2(i+1)\)
lines of order \(i\). By \eqref{eq:torsion-degree}, each of them has degree
\(i\hf(E)\). We refine the decreasing filtration by order into a full flag by these
lines, as in Lemma~\ref{lem:filtered-det}.

(b) \emph{The norms.} At the good places, the lattices of
n\textsuperscript{o}~\ref{sec:index} make \(\ev\) integral. Each monomial
line is a direct summand with the prescribed norm, also above \(p\), where
sections may meet on the special fibre. At the split multiplicative places,
the Laurent coordinates and the coefficient norms of
Appendix~\ref{sec:theta} give the required split flag and contraction. At
the archimedean places, the Gaussian frames of Lemma~\ref{lem:complex-norm}
give Hermitian norms with the prescribed graded norms.

(c) \emph{The divisibility.} For a place \(v\) of \(K\), let
\(I_v\subset\Gal(K/\Q)\) be its inertia group. Let \(v\) be a place above a
prime \(q\) such that \(\gamma\in\bar\rho_{E,p}(I_v)\), and put
\(U=\Q_q^{\rm ur}\). By Proposition~\ref{prop:depth}, \(\Gal(U(t)/U)\) acts
faithfully on \(E[p]\), so \(U(t)=U(E[p])\subset UK_v\). Choose a finite
unramified extension \(U_0\) of \(\Q_q\) such that the construction of
Proposition~\ref{prop:depth} is defined over \(U_0(t)\) and
\(U_0(t)\subset M=K_vU_0\). Then \(M/K_v\) is unramified and
\(e(M/U_0(t))=e(K_v/\Q_q)/e\). The good models, and their section and jet
lattices, agree after base change to \(M\), and Smith exponents are
multiplied by the ramification index under this base change. Applied over
\(U_0(t)\), Proposition~\ref{prop:index} therefore gives
\[
 \frac{s_v}{e(K_v/\Q_q)}\ge\frac{m_q}e\,H_k(d).
\]

(d) \emph{The weights.} Fix a place \(v_0\) above \(q\). As \(g\) runs
through \(\Gal(K/\Q)\), the place \(gv_0\) runs through the places above
\(q\), each equally often, and \(I_{gv_0}=gI_{v_0}g^{-1}\). Hence
\(\gamma\in\bar\rho_{E,p}(I_{gv_0})\) if and only if
\(\bar\rho_{E,p}(g)^{-1}\gamma\,\bar\rho_{E,p}(g)\in\bar\rho_{E,p}(I_{v_0})\).
Since \(\bar\rho_{E,p}\) maps \(\Gal(K/\Q)\) onto \(N_p\), this conjugate
runs uniformly through the \(N_p\)-conjugacy class of \(\gamma\). So the
proportion of places above \(q\) at which \(\gamma\) lies in inertia is
\(\theta_q\), the proportion of the conjugates of \(\gamma\) that lie in
\(I(q)\). Since
\(-\log|\varpi_v|_v=\log q/e(K_v/\Q_q)\), the left side of
\eqref{eq:degree-comparison} is at least
\(H_k(d)\sum_q\theta_q(m_q/e)\log q\).

(e) \emph{The degree of \(G\).} The \(n\) selected lines are distinct, and
there are at most \(p^2(i+1)\) of each order \(i\). Their orders therefore
add up to at most \(an+p^2\Sigma_{k,a}\), and
\(\ndeg G\le(an+p^2\Sigma_{k,a})\hp\).

Inserting (c)--(e), \eqref{eq:degree} and Lemma~\ref{lem:complex-norm} into
\eqref{eq:degree-comparison}, and dividing by \(d^2\), gives
\eqref{eq:global}. \qed

\subsection{The archimedean norm}

\begin{lemma}\label{lem:complex-norm}
For every complex embedding \(\sigma\),
\[
 \log\|\ev_\sigma\|+\frac12\log\frac{2\pi}d\le C_k\bigl(\log p+\log(2+h)\bigr).
\]
\end{lemma}

\begin{proof}
Write \(E(\C)=\C/(\Z+\tau\Z)\) with \(\tau\) in the fundamental domain, and
translate the coordinate \(w=(w_1,w_2)\) to a graph point. By
\eqref{eq:metric}, there is a holomorphic frame of squared norm
\(\exp(-\pi d(|w_1|^2+|w_2|^2)/y)\). Give \(w^\alpha\) the squared norm
\((y/\pi)^{|\alpha|}\); the induced graded norms are those of the flag.

On the polydisc of radius \(r_0=\min(1,\sqrt{y/d})/4\), which embeds in the
torus, the frame has squared norm at least \(e^{-\pi/8}\). The Haar
probability measure is the Euclidean measure divided by \(y^2\), and the
Euclidean integral of \(|w^\alpha|^2\) over the polydisc is
\(\pi^2r_0^{2|\alpha|+4}/((\alpha_1+1)(\alpha_2+1))\). By orthogonality,
the squared norm of the coefficient of \(w^\alpha\) of a section \(\varphi\)
is at most
\[
 \|\varphi\|^2e^{\pi/8}\pi^{-|\alpha|-2}(\alpha_1+1)(\alpha_2+1)
 \bigl(16\max(d,y)\bigr)^{|\alpha|+2}.
\]
Summing over \(|\alpha|<k\) and over the \(p^2\) points gives
\[
 \|\ev_\sigma\|^2\le p^2e^{\pi/8}\pi^{-2}\binom{k+3}4\bigl(16\max(d,y)\bigr)^{k+1}.
\]
By \eqref{eq:height-upper} and \(d\le kp\), one has
\(\max(d,y)\le\max(k,2)p(2+h)\). The remaining constants contribute
\(\pi/16+\frac12\log(2/(\pi d))<1\), which is absorbed since
\(\log p+\log(2+h)>1\).
\end{proof}

\section{Proofs of Theorems~\ref{thm:main} and~\ref{thm:abc}}\label{sec:assembly}

\subsection{The bounds at the primes of proximity}\label{sec:theorem4}

\begin{theorem}\label{thm:inertia}
\begin{enumerate}
\item[(i)] \(\log S_3+\log S_{4,{\rm lin}}\le10h/p\).
\item[(ii)] For every \(\eta>0\) there is an effectively computable number,
independent of \(E\), above which \(W\le(2\sqrt2/9+\eta)h\).
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Take \(k=1\), \(a=0\) and \(d=2\lfloor p/4\rfloor\) in
Proposition~\ref{prop:global}. For the two linear types \(\theta_q=1\), and
the table of n\textsuperscript{o}~\ref{sec:weights} gives
\[
 \log S_3+\log S_{4,{\rm lin}}\le\frac5{d/4-1}
 \Bigl(\hp+C_1\bigl(\log p+\log(2+h)\bigr)\Bigr).
\]
For \(p\ge p_\ast\) one has \(d/4-1\ge p/9\) and \(C_1<7\), and the
parenthesis is at most \(h/8\) by \eqref{eq:height-budget}
(Appendix~\ref{app:constants}). This gives (i).

(ii) For the antilinear type, \(\theta_q=2/(p+1)\) and
\(m_q/e=v_q(j-1728)/2\), so the sum in \eqref{eq:global} is \(W/(p+1)\). Fix
a rational number \(0<\lambda<1/\sqrt2\) and an integer \(k\), and put
\(b=\lambda k\) and \(d=2\lfloor bp/2\rfloor\). Then the hypotheses of
Proposition~\ref{prop:global} hold for \(p\) large, and, using \(d\ge bp-2\)
and \eqref{eq:height-budget}, one obtains \(W/h\le U_{k,a,b}(p)\), with
\begin{equation}\label{eq:U}
 U_{k,a,b}(p)=\frac{4(1+1/p)}{b-(4k+2)/p}
 \Biggl[\frac{1+12000/p}{12}\Bigl(1+a+\frac{\Sigma_{k,a}}{(b-2/p)^2}\Bigr)
 +\frac{1200\,C_k\log p}p\Biggr].
\end{equation}
This holds as soon as \(p>p_\ast\), \(bp>4k+2\) and
\(p>\frac32(1/\sqrt2-\lambda)^{-1}\), and on this range \(U_{k,a,b}(p)\)
decreases with \(p\) (Appendix~\ref{app:constants}).

For \(a=0\), one has \(\Sigma_{k,0}=k(k^2-1)/3\), and \(U_{k,0,b}(p)\) tends to
\[
 \frac1{3\lambda k}+\frac{1-1/k^2}{9\lambda^3}
\]
as \(p\to\infty\). Choose \(\lambda\) close to \(1/\sqrt2\), and then \(k\)
large, so that this limit is less than \(2\sqrt2/9+\eta\). Since
\eqref{eq:U} is explicit and decreasing, the corresponding threshold for
\(p\) is effective. It does not depend on \(E\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}

By Theorem~\ref{thm:inertia}(i), \eqref{eq:rad-split} and \(p\le600h\),
\[
 \frac{\log R}h\le\frac56+\frac W{2h}+\frac{8+600(\log p+6)}p ,
\]
since \(\log6+\frac12\log1729<6\). Given \(\eta>0\), take \(p\) above the
threshold of Theorem~\ref{thm:inertia}(ii) for \(\eta\), and large enough for
the last term to be less than \(\eta/2\). This proves the first assertion.

For the second, take \(k=34\), \(a=5\) and \(d=24p\) for all three types. The
condition \(d<34(p/\sqrt2-3/2)\) holds for \(p\ge10^{10}\), and one has
\[
 \Sigma_{34,5}=10150,\qquad C_{34}<150,\qquad H_{34}(24p)/(24p)^2\ge6p-34 .
\]
With
\(Z_0=(6+10150/576)\hp+150(\log p+\log(2+h))\), the three cases of
\eqref{eq:global} give
\[
 \log S_3\le\frac{3Z_0}{6p-34},\qquad
 \log S_{4,{\rm lin}}\le\frac{2Z_0}{6p-34},\qquad
 W\le\frac{(p+1)Z_0}{6p-34},
\]
and \eqref{eq:rad-split} becomes
\[
 \frac{\log R}h\le\frac56+\frac{p+7}{2(6p-34)}\cdot\frac{Z_0}h
 +\frac{1+600(\log p+6)}p .
\]
For \(p\ge10^{10}\), one has \(Z_0/h<197/100\), the factor of \(Z_0/h\) is at
most \(10001/120000\), and the last term is less than \(10^{-5}\)
(Appendix~\ref{app:constants}). Hence
\(\log R/h\le11970317/12000000<499/500\). \qed

\subsection{Proof of Theorem~\ref{thm:abc}}

Put \(g=\gcd(A,1728)\). The integers \(T/g\), \(1728B/g\) and \(A/g\) are
pairwise coprime, the first two add up to the third, and their radical
divides \(R\). The largest of them in absolute value is at least
\(e^h/1728\), so \ABC\ gives
\begin{equation}\label{eq:abc-compare}
 h\le(1+\epsilon)\log R+\log(1728K_\epsilon).
\end{equation}

Put \(\eta=\frac12\bigl((1+\epsilon)^{-1}-c\bigr)>0\) and
\(\delta=1-(1+\epsilon)(c+\eta)>0\). If \(p>p_\eta\) is nonsurjective for
\(E\), Theorem~\ref{thm:main} and \eqref{eq:abc-compare} give
\(\delta h\le\log(1728K_\epsilon)\). Since \(p\le600h\), it follows that
\(p\le600\log(1728K_\epsilon)/\delta\). So
\(p_0=\max\{p_\eta,\lceil600\log(1728K_\epsilon)/\delta\rceil\}\) has the
required property.

If \(0<\epsilon<1/499\), the second part of Theorem~\ref{thm:main} allows one
to replace \(p_\eta\) by \(10^{10}\) and \(\delta\) by
\(1-(1+\epsilon)\frac{499}{500}\). For \(\epsilon=10^{-3}\) this is
\(\delta=501/500000\), and \(600/\delta<600000\). \qed

\section{Two consequences}\label{sec:consequences}

\begin{corollary}\label{cor:baker}
Assume Baker's explicit abc conjecture \cite[conj.~4]{Baker}. Then
\(\bar\rho_{E,p}\) is surjective for every elliptic curve \(E\) over \(\Q\)
without complex multiplication and every prime \(p>10^6\cdot2000^{1999}\).
\end{corollary}

\begin{proof}
Let \(N=\rad(xyz)\), and let \(s\) be the number of primes dividing \(N\). For
\(N>2\), Baker's conjecture bounds the largest entry by
\(6N(\log N)^s/(5\,s!)\). For \(\epsilon=10^{-3}\), the exponential series
and \(N\ge s!\) give
\[
 \frac{(\log N)^s}{s!\,N^\epsilon}\le\frac{(2/\epsilon)^s}{N^{\epsilon/2}}
 \le\Bigl(\frac{((2/\epsilon)^{2/\epsilon})^s}{s!}\Bigr)^{\epsilon/2}
 \le\exp\bigl((2/\epsilon)^{2/\epsilon-1}\bigr).
\]
The case \(N=2\) is immediate. So one may take
\(K_{1/1000}=\frac65\exp(2000^{1999})\) in Theorem~\ref{thm:abc}
(Appendix~\ref{app:constants}).
\end{proof}

Studnia proved that congruences modulo \(23\) to \(y^2=x^3-23\) are trivial
\cite[th.~A]{Studnia}. Theorem~\ref{thm:abc} gives a statement for large
primes that holds for all rational CM curves at once.

\begin{corollary}\label{cor:CM}
Assume \ABC\ for some \(0<\epsilon<c^{-1}-1\). There is a number \(P_0\),
depending only on \(\epsilon\) and \(K_\epsilon\), with the following
property. Let \(E\) be an elliptic curve over \(\Q\) with complex
multiplication, and \(F\) any elliptic curve over \(\Q\). If \(p>P_0\) and
\(E[p]\simeq F[p]\) as Galois modules, then \(E\) and \(F\) are
\(\Q\)-isogenous.
\end{corollary}

\begin{proof}
The rational CM \(j\)-invariants form a finite set \cite[ch.~II]{Silv}. For
\(p\) prime to the discriminants of the corresponding orders,
\(\End(E_{\overline\Q})/p\End(E_{\overline\Q})\) is an \'etale quadratic
algebra acting faithfully on \(E[p]\). Galois normalizes it, hence also the
Cartan subgroup of its units. So \(\bar\rho_{F,p}\) is not surjective, and
\(F\) has complex multiplication for \(p>p_0\), by Theorem~\ref{thm:abc}.

Suppose that \(E\) and \(F\) are not isogenous. Let
\(\pi\colon Y=E\times F\to Y'\) be the quotient by the graph of
\(E[p]\simeq F[p]\); it is a \(\Q\)-isogeny of degree \(p^2\). The stable
Faltings height of \(Y\) lies in a finite set. By Gaudron and R\'emond
\cite[th.~1.4]{GRiso}, there is a \(\Q\)-isogeny \(Y'\to Y\) of degree at
most an absolute constant \(D\).

Both factors have \(\Q\)-endomorphism ring \(\Z\), and there is no nonzero
\(\Q\)-homomorphism between them. So the composite \(Y\to Y'\to Y\) is
\(([u],[v])\) with \(u,v\in\Z\). Since each projection of the graph is onto,
\(p\) divides \(u\) and \(v\). Hence \(p^4\le Dp^2\). This bounds \(p\), and
\(P_0\) can be taken to be the largest of this bound, \(p_0\), and the
excluded primes.
\end{proof}

\begin{remarks}
1) If \(P_0\) is allowed to depend on \(E\), Corollary~\ref{cor:CM} is a
case of the weak form of a conjecture of Frey and Mazur \cite{Frey}. This
weak form is noted in \cite[\S3.4]{KMO} to be a known consequence of abc,
for every elliptic curve over \(\Q\); neither Theorem~\ref{thm:abc} nor
complex multiplication is needed. Recall the argument. Let \(N_E\) be the
conductor of \(E\), and suppose \(j(F)\ne0,1728\); otherwise \(F\) has
complex multiplication, and its stable Faltings height takes one of two
values. At a prime
\(q\nmid6pN_E\) the module \(F[p]\simeq E[p]\) is unramified, so \(F\) has
good reduction at \(q\), or multiplicative reduction with
\(p\mid v_q(\Delta_F)\). Hence at such \(q\) the valuation of the
denominator of \(j(F)\) is divisible by \(p\), and the positive valuations
of \(j(F)\) and \(j(F)-1728\) are divisible by \(3\) and \(2\). The count of
Proposition~\ref{prop:radcount} then gives, in the notation of the
introduction applied to \(F\),
\[
 \log R(F)\le\Bigl(\frac56+\frac1p\Bigr)h(F)+\log\rad(6pN_E)
 +\frac12\log1729,
\]
and \eqref{eq:abc-compare} bounds \(h(F)\) by \(O(\log N_E+\log p)\). The
isogeny estimate, applied to \(E\times F\) as in the proof above, then
bounds \(p\) in terms of \(E\).

2) The point of Corollary~\ref{cor:CM} is therefore that \(P_0\) does not
depend on \(E\). When \(j(E)\ne0,1728\), this also follows from Remark~1:
one may twist \(E\) and \(F\) by the same quadratic character, and so reduce
to finitely many curves \(E\). When \(j(E)=0\) or \(1728\), the curve \(E\)
runs through infinitely many sextic or quartic twists, of unbounded
conductor, and Remark~1 gives no control of the primes \(q\nmid6p\) at which
inertia acts on \(E[p]\) through an automorphism of \(E\) of order \(3\),
\(4\) or \(6\). Inertia acts in the same way on \(F[p]\). So, when \(p\) is
inert in the field of complex multiplication and \(F\) has no complex
multiplication, such a prime belongs to \(\mathcal S_3\) or
\(\mathcal S_{4,{\rm lin}}\) for \(F\)
(n\textsuperscript{o}~\ref{sec:radcount}), and it is
Theorem~\ref{thm:inertia}\,(i) that controls it. We do not know how to
obtain the uniformity in \(E\) without this.
\end{remarks}

\appendix

\section{Theta functions}\label{sec:theta}

This appendix defines the norms at the multiplicative places and at infinity
used in Sections~\ref{sec:keyformula} and~\ref{sec:comparison}, and proves
Proposition \ref{prop:theta-metrics}.

\subsection{The theta metric}

At a split multiplicative place use the Tate coordinate \(x\) on
\(\mathbf G_m/Q^\Z\), and at a complex place use
\(x=e^{2\pi iz}\), \(Q=e^{2\pi i\tau}\). Write
\begin{align*}
 t_0&=-\log|Q|, & r&=-\frac{\log|x|}{t_0},\\
 \mathcal{P}(Q)&=\prod_{m\ge1}(1-Q^m), &
 \Theta(x)&=(1-x)\prod_{m\ge1}(1-Q^m x)(1-Q^m/x).
\end{align*}
The function \(\Theta\) has simple zeros at \(Q^\Z\) and satisfies
\(\Theta(Qx)=-x^{-1}\Theta(x)\). In a frame \(e(x)\) on the
multiplicative cover the section of \(L\) obtained from \([0]\) and
\(\alpha_0=dx/x\) is \(-\Theta(x)/\mathcal{P}(Q)^2\). The function
representing this section has derivative one at \(x=1\), which
agrees with the rigidification. A section of \(L^{\otimes d}\)
then has coefficient \(f\) with \(f(Qx)=(-1)^d x^{-d}f(x)\).
Use the pointwise norm
\begin{equation}\label{eq:metric}
       \|f(x)e(x)^d\|=|f(x)|\exp\bigl(dt_0(r-r^2)/2\bigr).
\end{equation}
The factors of automorphy cancel in the norm. At infinity the
quadratic in \(\operatorname{Im}z\) gives the invariant curvature
metric and we give \(V_d\) the \(L^2\) norm for Haar probability
measure. At a Tate place we give \(V_d\) the supremum norm for
\eqref{eq:metric} on geometric points.

\subsection{Section and jet norms}

For even \(d>0\) and \(0\le j<d\), put \(c_j=(j-d/2)^2/(2d)\) and
\[
 g_j(x)=\sum_{a\equiv j\bmod d} Q^{(a-d/2)^2/(2d)}x^a .
\]
At infinity fractional powers of \(Q\) use the chosen \(\tau\).
At a Tate place the Laurent series
\[
 Q^{-c_j}g_j(x)=\sum_{n\in\Z}
                Q^{nj+dn(n-1)/2}x^{j+dn}
\]
is defined over \(K_v\). The powers \(Q^{c_j}\) may be taken over a
finite extension. Their absolute values have a unique choice.
The transformation law determines an automorphic Laurent series
from \(d\) successive coefficients. Algebraic sections inject
into this space through the multiplicative cover, and their
dimension is \(d\) by Riemann--Roch. Thus the \(g_j\) form a basis
after the indicated normalization. In
\eqref{eq:metric} the summand indexed by \(a\) has norm
\begin{equation}\label{eq:summand}
           \exp\bigl(-dt_0(r+a/d-1/2)^2/2\bigr).
\end{equation}
At a Tate place the supremum of the norm of \(\sum c_jg_j\)
is \(\max_j |c_j|\). The upper bound follows term by term. For
an index \(j\) attaining the maximum take \(r=1/2-j/d\). The
summand at \(a=j\) then strictly dominates the other summands.
Such an \(r\) is realized after a finite extension.
Consequently the basis \(Q^{-c_j}g_j\) over \(K_v\) gives a
weighted maximum norm with weights \(|Q|_v^{-c_j}\).
Use products of the weights on the tensor and exterior bases.
These norms are independent of the weighted maximum basis.
Indeed the determinant expansion bounds all minors of a
contraction in the product weights. Applying this to the change
of basis and its inverse proves the assertion.

At a Tate point \(x_0\) write \(x=x_0(1+\xi)\) and take the
frame \(e(x)^d\). Formula \eqref{eq:summand} and the integral
binomial coefficients of \((1+\xi)^a\), also for negative \(a\),
bound every jet coefficient by the source norm when the
coefficient is measured in the fibre at \(x_0\). The series for
a jet coefficient converges since the valuations grow
quadratically in \(a\). The differential \(d\xi\) at the centre
is \(\alpha_0\), of norm one. Replacing \(x_0\) by \(Q^a x_0\)
preserves \(\xi\) and changes the coefficient description by a
scalar and a factor \((1+\xi)^{-ad}\), by the automorphy law.
The scalar is accounted for by the fibre norm. The factor and
its inverse have integral Taylor coefficients and constant
coefficient one. Thus the maximum coefficient norm is
unchanged and the order-\(i\) graded norm is the fibre norm
times \(\|\alpha_0\|_v^i\). With these jet norms, evaluation is
contractive. On the product the expansion uses integral
binomial coefficients in each variable, with the product
weights on the tensor basis. At a good place it is restriction
from the model lattice to the lattice of jets.

At infinity, the Fourier modes in the real variable of
\(z=s+\tau r\) are orthogonal. Formula \eqref{eq:summand} gives
an orthogonal basis with squared norm
\begin{equation}\label{eq:gaussian}
           \|g_j\|^2=\int_\mathbf R e^{-dt_0 u^2}\,du
                    =(2dy)^{-1/2}.
\end{equation}

\subsection{Proof of the degree formula}

\begin{proof}[Proof of Proposition \ref{prop:theta-metrics}]
\emph{The isomorphisms.} The divisor of \([n]^*[0]\) has degree \(n^2\) and its points sum
to zero on the generic fibre. This gives \([n]^*L\simeq L^{\otimes n^2}\).
For \eqref{eq:line}, the homomorphisms to the dual agree by
\(d\sum x_i^2=(\sum x_i)^2+\sum_{i<j}(x_i-x_j)^2\) and the
pullback formula for the polarization homomorphism.
Their quotient bundle lies in \(\operatorname{Pic}^0(E^d)\).
Its restrictions to the factors are trivial, by symmetry of
\(L\), so the bundle itself is trivial. The rigidification
fixes the isomorphisms in both cases.

\emph{Isometry at good places.} At a good place the isomorphisms extend to the model. In each case
the domain is a power of the smooth elliptic model with an
irreducible special fibre. The divisor of the rational
isomorphism is vertical, hence a multiple of that fibre.
Its value at the zero section is the identity of the integral
rigidified fibres. Thus the multiple is zero. The extension is
an isometry for the model metrics, including in residue
characteristic dividing \(n\) or \(d\).

\emph{Isometry at Tate and complex places.} At a Tate or complex place, the coefficient \(f(x^n)\) on the
pullback \([n]^*L\) acquires the factor
\((-1)^n Q^{-n(n-1)/2}x^{-n^2}\) under \(x\mapsto Qx\).
Multiplying by \(x^{n(n-1)/2}\) gives the section law for
\(L^{\otimes n^2}\), and the multiplier is \(1\) at \(x=1\).
For \eqref{eq:line}, consider the product on the right in
multiplicative coordinates \(x_i\). Under \(x_i\mapsto Qx_i\)
the sum factor has multiplier \(-(\prod_jx_j)^{-1}\).
The difference factors for \(j>i\) have multipliers
\(-x_j/x_i\), and those for \(j<i\) have multipliers
\(-Q^{-1}x_j/x_i\). The combined multiplier is
\((-1)^dQ^{-(i-1)}x_i^{-d}\). Thus multiplication by
\(\prod_i x_i^{i-1}\) gives the section law on the left
and takes value \(1\) when all \(x_i=1\).
These analytic identifications are the algebraic ones:
their ratios are nowhere-vanishing global analytic functions
with value \(1\) at the origin. Such a function is constant
by \(Q\)-periodicity and its Laurent expansion in each variable.

For the norms of these maps use \(G(r)=r-r^2\) in
\eqref{eq:metric}. In the multiplication identity the
logarithm of the norm ratio, divided by \(t_0/2\), is
\[
          -rn(n-1)+n^2G(r)-G(nr)=0 .
\]
In \eqref{eq:line} it is
\[
 d\sum_i G(r_i)-G\Bigl(\sum_i r_i\Bigr)
                 -\sum_{i<j}G(r_i-r_j)-2\sum_i(i-1)r_i=0 .
\]
This checks the isometries in both types of uniformization.
Taking \(nP=0\), the first identity gives \(n^2\ndeg L(P)=0\)
since \(L(0)\) is rigidified by a vector of norm one at all places.

\emph{The determinant section.} To construct \(D_\alpha\), apply \eqref{eq:line} to the target
of the evaluation determinant. The determinant vanishes along
each diagonal by equality of rows. At the generic point of
\(S=0\) the \(P_i\) are distinct and
\(\cO_E(\sum_i[P_i])\simeq\cO_E(d[0])\), so there is a kernel.
The diagonals and the sum-zero fibre are distinct reduced
divisors. Hence the determinant is divisible by the product
of the canonical sections at the differences and at \(S\).
The quotient is a regular section of the constant line
\((\det V_d)^{-1}\otimes\omega^{\otimes b_d}\) on \(E^d\).
It is nonzero by Riemann--Roch at distinct points with nonzero
sum, and thus defines the claimed isomorphism.
This is the line-bundle form
of the elliptic determinant identity of type \(A\)
\cite[(2.2) and Proposition 3.4]{RosSch}.
Write \(\ev_{\mathbf P}\) for evaluation at the \(d\) points
of a tuple \(\mathbf P\). At a tuple with nonzero determinant,
the fibre isometry \eqref{eq:line} gives
\[
 \|D_\alpha\|
  =\|s_1\wedge\cdots\wedge s_d\|\,
     \frac{\|\bigwedge^d\ev_{\mathbf P}(D_\alpha)\|}
          {\|\bigwedge^d\ev_{\mathbf P}(s_1\wedge\cdots\wedge s_d)\|}
\]
for any basis \(s_1,\ldots,s_d\). The numerator of this ratio
is the product of the norms of the canonical sections with
differential \(\alpha\).

\emph{Its norm at good places.} At a good finite place, take \(\alpha\) minimal. Over a finite
unramified extension we can choose the \(P_i\) with distinct
reductions and sum nonzero on the special fibre. Evaluation then
induces an isomorphism on that fibre by Riemann--Roch. Its
determinant and the product of the canonical sections in
\eqref{eq:line} are both units. It follows that
\(\|D_\alpha\|_v=1\).

\emph{Its norm at Tate places.} At a Tate place take \(x_i=Q^{(i-1)/d}\). In each row of the
evaluation matrix, \eqref{eq:summand} gives exactly one
summand of norm one. These summands occur in distinct columns
since the corresponding \(a\)'s are \(d/2-(i-1)\). All
other entries have smaller norm. The evaluation determinant
of the \(g_j\) therefore has norm one. The skeleton coordinate
of \(S\) is \(1/2\) modulo one because \(d\) is even. For a
difference of grid points the coordinate is \(\pm l/d\)
modulo one, with \(d-l\) differences of magnitude \(l/d\).
At \(0<r<1\) the factors of \(-\Theta(x)/\mathcal{P}(Q)^2\)
are units. The logarithm of the norm of the theta product is
\[
    \frac{t_0}{8}+\frac{t_0}{2d^2}\sum_{l=1}^{d-1}l(d-l)^2
                     =e_d t_0,\qquad e_d=\frac{d^2+2}{24}.
\]
The determinant identity gives
\(\|D_{\alpha_0}\|_v=|\Delta(E,\alpha_0)|_v^{-e_d}\).

\emph{Its norm at complex places.} At a complex place take \(x_i=\zeta^{i-1}\) for a primitive
\(d\)-th root of unity \(\zeta\). This gives \(S\) with
coordinate \(-1\), and all frame weights are one. The Fourier
determinant of the evaluation of the \(g_j\) has absolute value
\(d^{d/2}\prod_j|g_j(1)|\). Jacobi's triple product gives
\begin{equation}\label{eq:triple}
 \prod_{j=0}^{d-1}g_j(1)=2Q^{e_d}\mathcal{P}(Q^d)^d
                                \prod_{m\ge1}(1+Q^m)^2.
\end{equation}
Indeed, apply the triple product with base \(Q^d\) and variable
\(Q^j\) to \(Q^{-c_j}g_j(1)\). The two lists of extra factors
are \(1+Q^{dm+j}\) and \(1+Q^{d(m+1)-j}\) for \(m\ge0\).
Together over \(j\) they give a factor \(2\) at exponent zero
and two factors at each positive exponent. We have
\(\sum_j c_j=(d^2+2)/24\). On the theta side the factors of
\(1-x_i/x_j\) have product of absolute value \(d^{d/2}\).
For each \(m\ge1\) the ordered differences in the remaining
factors contribute \(((1-Q^{dm})/(1-Q^m))^d\). The value at \(S\)
contributes \(2\prod_{m\ge1}(1+Q^m)^2\).
Together with the \(b_d\) factors \(\mathcal{P}(Q)^{-2}\), the
ratio of the norm of the theta product to the norm of the
evaluation determinant of the \(g_j\) is
\[
       |Q|^{-e_d}|\mathcal{P}(Q)|^{-(d+2b_d)}
                 =|\Delta(E,\alpha_0)|^{-e_d},
\]
since \(d+2b_d=24e_d\). By \eqref{eq:gaussian} we obtain
\(\|D_{\alpha_0}\|_\sigma=|\Delta(E,\alpha_0)|^{-e_d}(2dy)^{-d/4}\).

\emph{Conclusion.} At the Tate place \(\|\alpha_0\|_v=1\), while
\(\|\alpha_0\|_\sigma^2=4\pi y\) at infinity. This gives the
listed norm formula in the chosen local generators. For
arbitrary \(\alpha\), use
\(D_{\lambda\alpha}=\lambda^{b_d}D_\alpha\) and
\(\Delta(E,\lambda\alpha)=\lambda^{-12}\Delta(E,\alpha)\).
The identity \(12e_d-d/2=b_d\) gives the same scaling
on the right side. The product formula for \(\Delta(E,\alpha)\)
therefore gives
\[
                \ndeg\det V_d=-\frac d2\hf(E)
                                      +\frac d4\log\frac d{2\pi}.
\]
On \(E^2\), \(H^0(X,L_d)=V_d\otimes V_d\). At good places the
tensor of the model section lattices gives the model lattice on
the product, by base change and the corresponding formula on
the special fibre. At Tate and complex places we take the
product norms as above. Thus the determinant degree is
\(2d\,\ndeg\det V_d\), proving \eqref{eq:degree}.
\end{proof}

\section{Verification of the constants}\label{app:constants}

Every numerical comparison below reduces to a comparison of rational
numbers. For each lower bound on an exponential we use the partial sum
\[
              P_{63}(x)=\sum_{r=0}^{63}\frac{x^r}{r!}<e^x
              \qquad (x>0),
\]
which is rational when \(x\) is.

\subsection{The height inequalities}

The fundamental-domain bound \(y\ge\sqrt 3/2\) gives
\(|Q|\le e^{-\pi\sqrt 3}<1/200\).
Indeed, \(223/71<\pi<22/7\) and \(\sqrt 3>17/10\)
give \(\pi\sqrt 3>53/10\), and \(P_{63}(53/10)>200\).
Write \(r=|Q|\). The inequalities
\(-\log(1-u)\le u/(1-u)\) and \(\log(1+u)\le u\)
give
\[
 -\log|\Delta(Q)|\le 2\pi y+\frac{24r}{(1-r)^2},
 \qquad
 |\Delta(Q)|\le r\exp\bigl(24r/(1-r)\bigr).
\]
At \(r=1/200\) the first error is \(<1\) and the exponent
in the second bound is \(<1/2\). We have \(e^x\le(1-x)^{-1}\)
for \(0\le x<1\) by comparison of series. This gives
\(|\Delta(Q)|<2r\). If \(y>2\), then
\(r<e^{-12}<1/20000\), and the Eisenstein series satisfies
\[
 |E_4-1|\le\frac{240r}{1-16r}<\frac1{40}.
\]
Since \((39/40)^3>1/2\), the formula \(j=E_4^3/\Delta\)
gives \(|j|>1/(4r)\). For \(y\le2\), \(2\pi y<13\) follows
from \(4\pi<13\).
Finally \(-6\log y<6\log(20/17)<18/17\).
Inserting these estimates into the height formula of
Lemma \ref{lem:heights} proves \eqref{eq:height-upper}.

In the integral case, \(6400^2>4\cdot10^7\) and
\(4\log2<3\), using \(P_{63}(3/4)>2\). Also
\(p_\ast>6400(985+3)\). The inequality for \(h_{\rm LF}\)
in Lemma \ref{lem:height-floor} then gives
\(h>3p/1600-68\ge p/600\) on this range.
In the nonintegral case it suffices that \(\log 2>1/600\),
which follows from \(\log 2\ge 1/2\) by integrating \(1/x\).
For \(x>0\), the derivative of \(\log(2+x)/x\) has sign
equal to that of \(x/(2+x)-\log(2+x)\). This numerator starts at
\(-\log 2\) and has derivative \(-x/(2+x)^2\), so it is negative.
Together with \(2+p/600\le p\), this proves
\eqref{eq:height-budget}.

\subsection{Passage from the endpoints to all primes}

The function \((\log p)/p\) is decreasing for \(p\ge p_\ast\).
In \eqref{eq:U}, on the stated range, \(b-2/p\) and
\(b-(4k+2)/p\) are positive and increasing. All the remaining
factors or summands are positive constants or nonnegative
decreasing functions of \(p\). This proves monotonicity of
the bound used for \(W/h\). The last term in the asymptotic
bound for \(\log R/h\) also decreases to zero, since it is
a positive linear combination of \(1/p\) and \((\log p)/p\).

For \(k=1\), \(C_1=3+\log32<7\) by \(P_{63}(4)>32\).
The choice \(d=2\lfloor p/4\rfloor\) satisfies the injectivity
range since \(d\le p/2\) and \((1+3/p)^2<2\) for \(p\ge p_\ast\).
Moreover \(d/4-1\ge p/8-3/2\ge p/9\). At \(p=p_\ast\),
using \(P_{63}(17)>p_\ast\), the upper bound in
\eqref{eq:height-budget} for the parenthesis in the linear
estimate divided by \(h\) is at most
\[
           \frac{1+12000/p_\ast}{12}
                      +\frac{7\cdot1200\cdot17}{p_\ast}
                    <\frac18 .
\]
Monotonicity propagates the bound to \(p>p_\ast\), giving
the coefficient \(45/8<10\). The constant
\(\log6+\tfrac12\log1729\) is less than \(6\), since
\(P_{63}(6)^2>36\cdot1729\).

For the fixed estimate put \(P=10^{10}\). The injectivity condition
with \(k=34,\ d=24p\) is
\((24p+51)^2<2(17p)^2\).
After division by \(p^2\) the left side decreases, so it
suffices to check \(p=P\). We have
\[
 \sum_{i=6}^{33}(i-5)(i+1)=10150,\qquad \binom{37}{4}=66045.
\]
The tests \(P_{63}(12)>66045\) and \(P_{63}(7)>16\cdot34\)
give \(C_{34}<2+6+35(1+7)/2<150\).
For \(Z_0\) as in Section \ref{sec:assembly}, the expression
\[
     \left(6+\frac{10150}{576}\right)\frac{1+12000/p}{12}
          +150\cdot1200\frac{\log p}{p}
\]
is a decreasing upper bound for \(Z_0/h\).
Also \((p+7)/(2(6p-34))=1/12+76/(12(6p-34))\)
is decreasing. Using \(P_{63}(24)>P\), the three
endpoint comparisons needed there are
\begin{align*}
 \left(6+\frac{10150}{576}\right)\frac{1+12000/P}{12}
                   +\frac{150\cdot1200\cdot24}{P}
           &<\frac{197}{100},\\
 \frac{P+7}{2(6P-34)}&<\frac{10001}{120000},\\
 \frac{1+600(24+6)}{P}&<\frac{1}{100000}.
\end{align*}
The last bound also propagates by monotonicity of
\((1+600(\log p+6))/p\).
Their substitution into the radical estimate gives
\[
 \frac56+\frac{10001}{120000}\frac{197}{100}+\frac{1}{100000}
     =\frac{11970317}{12000000}<\frac{499}{500}.
\]
At \(\epsilon=10^{-3}\), \(1-(1+\epsilon)(499/500)=501/500000\)
and \(600/(501/500000)<600000\).
For Corollary \ref{cor:baker}, \(P_{63}(9)>6\cdot1728/5\)
and \(600000(2000^{1999}+9)+1<10^6\cdot2000^{1999}\)
give the stated cutoff including the ceiling.

\section*{On the use of AI}

The author has been subscribed to ChatGPT Plus since September 2026 and
mainly uses the chat mode and, currently, the model ChatGPT Sol~6.2. The
author cannot remember which models were used before Sol~6.2 became
available; Astra was tried for some time, but its usage limit would run out
within a few minutes. The author also used Codex with the model
Sol~6.2. In November 2026 the author signed up for a one-month trial of Claude Pro and has
been using the model Claude Opus~5.5 through Claude Code.

During the making of this paper AI was used in essentially every
step, from searching past results and analyzing other papers to thinking of
a methodology of proof and revising the results. The author played more the
role of an ``advisor'' than of the main researcher. Below, the author explains the process of obtaining the proofs in this paper.

The present work originated from the author's research interests in two
seemingly distinct areas of mathematics: the arithmetic of elliptic curves
and geometry over the field with one element (\(\mathbb F_1\)). The initial
motivation was to understand the role that ideas related to
\(\mathbb F_1\)-geometry play in S.~Mochizuki's inter-universal Teichm\"uller
theory (IUTT). In particular, the author was interested in understanding
which arithmetic structures can be retained independently of their original
additive or ring-theoretic structures, how such structures can be
transported between different mathematical settings, and whether
comparisons between their different realizations can yield new arithmetic
information.

This investigation gradually led to a broader methodological question:
whether one could extract from these ideas a mathematical mechanism that
could be developed independently of IUTT and applied to other problems in
arithmetic geometry. The author was looking for intermediate results,
\textit{easier} than the abc conjecture and the Riemann hypothesis, at which
IUTT and \(\mathbb F_1\)-geometry respectively aim.

Given the author's background in elliptic curves, the arithmetic of
elliptic curves appeared to be a natural setting in which to investigate
these ideas. The first problem considered was the Frey--Mazur conjecture.
The guiding question was whether an isomorphism between residual Galois
representations could be used to transport arithmetic structures between
elliptic curves, and whether the resulting comparison could force a
rigidity phenomenon.

During this investigation, the difficulties encountered in the chosen
approach led the author to consider Serre's uniformity problem,
particularly its remaining nonsplit Cartan case. The focus consequently
shifted from comparing two elliptic curves to studying the arithmetic
consequences of an additional endomorphism structure on the torsion of a
single elliptic curve. At this point the author began using Claude.

Further investigation revealed that a central obstruction was the absence
of sufficiently strong global arithmetic inequalities. More specifically,
although the residual Galois representation imposes substantial local
divisibility conditions, converting these conditions into global
restrictions requires inequalities relating heights, radicals and
arithmetic invariants. This observation led naturally to the study of
inequalities of abc type.

While the author was working on this problem, L.~Alp\"oge announced a proof
of the Riemann hypothesis obtained in collaboration with Claude
\cite{Alpoge}. After this announcement, the author obtained a first proof of
the results of the present paper, based on Arakelov geometry, and then
looked for a simpler one. The announcement provided a further source of
inspiration in this search, particularly regarding the amplification of
arithmetic constraints and the comparison of independently obtained
estimates. The proof presented here is the result of that search.

The research proceeded through repeated cycles of mathematical
exploration, critical examination, reformulation and refinement. The author
chose the research questions, selected the mathematical frameworks to be
investigated, evaluated the strategies proposed by the AI, and determined
the direction of subsequent investigations. In practice, ChatGPT and Codex
on one side and Claude on the other worked in a shared folder of notes,
each auditing the other's arguments.

The author has read the statements and followed the overall structure of
the proofs, but has not checked the arguments line by line; the detailed
checking was done by the AI systems. No other mathematician has yet
reviewed the paper.

Although the research was motivated in part by ideas from IUTT and the
announced proof of the Riemann hypothesis, the arguments in this paper do
not use those theories and do not rely on their conclusions.

\end{document}